\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,url}
\newtheorem{theorem}{Theorem}

\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}
\newcommand{\PBD}{\operatorname{PBD}}
\newcommand{\K}{\{5,7\}}
\title{Pairwise balanced designs with blocks of five and seven for every odd order above 263}
\author{Christopher Nelson\\
\small Multitude Observatory - Multipass AI LLC\\
\small ORCID 0009-0008-1359-2574}
\date{}
\begin{document}
\maketitle
\begin{abstract}
We construct pairwise balanced designs of index one with block sizes five and seven at 29 further orders in the list of Abel and Bennett. Together with earlier examples and the existence theorem of Abel and Bennett, these designs give every odd order greater than 263. At 423 we partition the translates of one six and two fours into fourteen parallel classes and add a point to each class. At 639 we join a design on 107 points to nineteen designs on 35 points along a common seven. We supply all 146,686 blocks for the 29 orders, a program that checks the 1,783,792 pairs, and a second program that reconstructs the designs from starters and smaller designs.
\end{abstract}

\section{The bound}
A $\PBD(v,\K)$ is a family of subsets of a set of $v$ points, each
subset (or block) of size five or seven, such that every unordered pair
of distinct points lies in exactly one block. Either size may be absent.

\begin{theorem}\label{bound}
For every odd $v>263$ there exists a $\PBD(v,\K)$.
\end{theorem}
\begin{theorem}\label{finite}
For each of the 29 orders in Table~\ref{counts}, there exists a
$\PBD(v,\K)$ with the indicated numbers of blocks of each size.
\end{theorem}

\begin{proof}[Deduction of Theorem~\ref{bound}]
Abel and Bennett \cite[Theorem 8.2]{ab} give existence for odd $v\ge5$
apart from thirteen definite exceptions, all at most 39, and a set
$P_{57}$ of 87 possible exceptions. The entries of $P_{57}$ greater
than 263 split into two lists. The first list is covered by
\cite[Theorem 1]{previous} and the second by Theorem~\ref{finite}.
\[
\begin{array}{r@{\quad}l}
\text{Earlier examples}&347,\ 351,\ 353,\ 355,\ 383,\ 399,\ 407,\ 413,\ 431,\ 435,\\
 &439,\ 453,\ 473,\ 483,\ 503,\ 519,\ 531,\ 533,\ 535\\[3pt]
\text{This paper}&279,\ 291,\ 299,\ 303,\ 359,\ 363,\ 419,\ 423,\ 443,\\
 &447,\ 459,\ 471,\ 475,\ 479,\ 507,\ 559,\ 639
\end{array}
\]
This exhausts the possible exceptions in the stated range.
\end{proof}

\begin{table}[ht]
\centering
\caption{Orders and numbers of blocks of sizes five and seven.}\label{counts}
\begin{tabular}{rrr@{\qquad}rrr@{\qquad}rrr}
\toprule
$v$&$b_5$&$b_7$&$v$&$b_5$&$b_7$&$v$&$b_5$&$b_7$\\
\midrule
77&133&76&237&2385&196&443&5941&1833\\
95&247&95&253&2583&288&447&8979&471\\
107&250&151&279&3099&371&459&7233&1561\\
115&456&95&291&1164&1455&471&6123&2355\\
153&852&148&299&2920&731&475&4275&3325\\
157&750&226&303&4443&63&479&7708&1781\\
173&946&258&359&3694&1301&507&9633&1521\\
177&1377&86&363&5808&363&559&5031&5031\\
179&688&431&419&5521&1541&639&17673&1291\\
235&702&975&423&7260&793&&&\\
\bottomrule
\end{tabular}
\end{table}

All 29 entries belong to $P_{57}$ and are disjoint from the 27 in
\cite{previous}. In particular, the examples at $95,107,115,179$
in \cite{old} used respectively $36,75,100,43$ blocks of size nine.
Here we can dispense with all those blocks by changing the designs.
The example at 107 then provides the filling that we use at 639.

For two other entries, Dinitz \cite{updates} credits 263 to Yu, Sun,
Wu and Abel, and Khoruzhii \cite{kh} reports an $S(2,7,211)$.
Neither report enters the proof. Using the reported result at 263 as well would give every odd order greater than 255. We make no priority claim, since
unindexed or inaccessible work may contain other examples.
We leave 43 and 255 undecided. We claim neither sharpness of
the bound nor uniqueness, classification or resolvability. In particular
our example at 253 includes fives and leaves the question of sevens
alone untouched.

\section{Certificates}
\begin{proof}[Proof of Theorem~\ref{finite} by finite verification]
For each order $v$ use the list under its decimal key in
\texttt{anc/blocks.json}, with points $0,\ldots,v-1$.
The following algorithm uses only integer operations after parsing.
Check that the keys are exactly the orders in the table and occur once.
For each order start with a zero array of length $v^2$ and two counters.
For each block do the following.
\begin{enumerate}
\item Check that it is a list of five or seven distinct integer labels
in range. Increment the corresponding counter.
\item For each pair $x<y$ in the block, require that position $vx+y$
is zero and set it to one.
\end{enumerate}
Finally check that every position $vx+y$ for $0\le x<y<v$ is one
and that the counters agree with Table~\ref{counts}.
The positions are distinct for distinct pairs by division with
remainder. Thus any second occurrence fails the zero test and any
omission fails the last test. All tests passed, with 117,874 fives
and 28,812 sevens in total.
\end{proof}

From the directory containing \texttt{anc}, run the following with
Python 3.10 or later and its standard library.
\begin{verbatim}
python -I -S anc/verify.py
python -I -S anc/rebuild.py
\end{verbatim}
The respective last lines are
\begin{verbatim}
PASS 29 designs 146686 blocks 1783792 pairs
All 29 designs match
\end{verbatim}
The second program contains the starters and necessary smaller designs. It builds the designs,
checks pairs again and compares the lists up to point order within
blocks and order of blocks, retaining multiplicities. The first program
suffices for the proof. Neither the success rate of the heuristic
searches for starters nor any assumption of symmetry enters the
verification. The computation concerns the stated lists, and the
infinite conclusion uses the cited existence theorem for the other
orders.

\section{Mixing fours and sixes at order 423}

Use $G=\F_2^4\times\Z_3\times\Z_7$ and 87 extra points.
Here $\Z_n$ denotes addition modulo $n$. Encode $(x,y,z)$ by
$21x+7y+z$, with $x$ a four-bit integer and addition of first
coordinates given by exclusive or, written $\oplus$.
Let $H=\F_2^4\times\{0\}\times\{0\}$. We need rows whose translates
cover pairs in different cosets of $H$, and a partition of the
translates of the even rows into parallel classes. A parallel class
is a collection of disjoint rows covering $G$.
The useful freedom is that a class may contain both fours and sixes.

\subsection{Rows}
Define $R=(0)(1\ 2\ 3)$ on the two-bit integers, and set
\[
 T(4u+w,y,z)=(4R(u)+R(w),y,2z),\qquad 0\le u,w<4.
\]
It is an automorphism of order three. Use the five
$D=\{(0,i\bmod 3,i\bmod 7):i\in\{0,1,4,14,16\}\}$
and the rows below. Entries in this display are triples.
\begin{verbatim}
C   (1,0,1) (2,1,2) (3,2,4) (4,0,3) (8,1,6) (12,2,5)
B   (0,0,0) (6,0,5) (1,1,0) (7,1,4)
A   (0,0,0) (6,0,6) (12,1,4) (13,1,0)
S   (0,0,0) (1,2,6) (2,2,5) (3,2,3) (7,1,3) (9,1,6) (14,1,5)
F   (0,0,0) (12,2,5) (4,2,3) (8,2,6)
U1  (0,0,0) (1,2,3) (3,2,1) (4,2,4)
U2  (0,0,0) (7,2,2) (10,1,1) (15,1,5)
U3  (0,0,0) (6,2,6) (10,2,4) (12,1,6)
U4  (0,0,0) (7,2,6) (14,0,6) (15,2,3)
\end{verbatim}
Take $D,S,C,B,A$ once each, followed by the following 17 fours in order.
\[
 F,\ TB,\ T^2B,\ TA,\ T^2A,\quad
 (U_i,TU_i,T^2U_i)_{i=1}^4.
\]
The $20+42+30+19\cdot12=320$ ordered differences of distinct entries
within the 22 rows are exactly the triples $(x,y,z)$ with $(y,z)\ne(0,0)$,
each once. This small enumeration is the first difference test in
\texttt{mixed} in \texttt{rebuild.py}. Develop all 22 rows by all
336 translations. For a pair in different cosets, the ordered difference
determines the row and positions, then the first point determines the
translation. No pair within a coset occurs.

\subsection{The fourteen classes}
Write $\F_2^4=K\oplus L$ with $K=\{0,1,6,7\}$ and
$L=\{0,2,8,10\}$. For each $(a,b)\in L\times\Z_3$ take one class
from the following table. Use all shifts
$(a\oplus d\oplus k,b+e,z)$ for the indicated $k$ and all $z\in\Z_7$.
\[
\begin{array}{c|rrl}
\text{row}&d&e&k\\ \hline
 C&0&0&0,1,6,7\\
 B&8&2&0,1\\
 A&10&0&0,7\\
 A&10&1&1,6
\end{array}
\]
It suffices to check $(a,b)=(0,0)$. Ignore the last coordinate,
since all seven shifts occur. For a fixed middle coordinate the
$C$ shifts cover whole cosets of $K$. In layers $0,1,2$ their
representatives in $L$ are respectively $\{0,2\},\{2,8\},\{2,10\}$.
The $B$ shifts supply coset 8 in layers 2 and 0. The first $A$ line
supplies coset 10 in layer 0 and coset 0 in layer 1. The second
supplies coset 10 in layer 1 and coset 0 in layer 2. In each of
these last three lines the two shifts in the first coordinate split
each indicated coset into two disjoint pairs. This proves coverage
once in every layer.

For each $k=6,7$ take one more class consisting of $B$ shifted by
$(a\oplus k,b,z)$ for all $a\in L$, $b\in\Z_3$, $z\in\Z_7$.
The first coordinates of $B$ run through $K$, so each is a parallel
class. By the direct sum decomposition, the fourteen classes use
every translate of $C,B,A$ once. In particular the two lines for $A$
use complementary sets of $k$.

\subsection{Finishing the design}
For each remaining four choose the lexicographically first
$1\le u<w\le15$ such that
\[
 c(x)=2\langle u,x\rangle+\langle w,x\rangle
\]
takes all four values on its first coordinates. The inner products
are binary, read as integers zero or one. The search through the
105 choices succeeds for each row. Separate the shifts by the four
values of $c$ on their first coordinate. Each part is a parallel
class, since for every point the shifts taking the four entries
to it have four different images under the binary linear map.

Attach one new point per class to all rows of that class, taking
$336,\ldots,417$ in order. Use lexicographic order of $(a,b)$, then
$k=6,7$, then the 17 fours in order with class labels $0,1,2,3$.
These $14+17\cdot4=82$ points now each meet every point of $G$ once.

Put the 87-point design of \cite{previous} on $336,\ldots,422$,
mapping its block $(12,20,29,65,67)$ to $418,\ldots,422$ in that
order and the rest in increasing order. On each coset of $H$ use
the affine plane on $\F_4^2$. Adjoin to every line its point at
infinity from the common five $418,\ldots,422$, one point per
direction. Two affine points determine one line, and each point
lies on one line in each direction. Keep the common five only in
the 87-point design. This covers exactly the remaining pairs.
The counts are
\[
 b_5=20\cdot336+120+21\cdot20=7260,\qquad
 b_7=2\cdot336+121=793.
\]

\section{A construction for the largest entry}
Here we give all the starters needed for 639 without referring to the
block file. In each of the next two displays the first column gives a length $h$.
Replace the rest of the row $B$ by the $h$ rows $T^jB$ for
$0\le j<h$, in that order. We call these the expanded rows. A row
with $h=1$ is invariant as a set.

\subsection{The 107 points}
Use four copies of $A=\F_5^2$ and seven extra points $100,\ldots,106$.
Label $(i,a,b)$ by $25i+5a+b$, with $0\le i<4$. Here $T$ fixes the
layer and sends $(a,b)$ to $(-b,a-b)$. This map has order three.
\begin{verbatim}
1   50   3  12  15  54  56  70
1   75  61  71  73  79  81  95
1   50  11  21  23  27  43  35
1   75  32  44  34  52  68  60
1    0   1  24   5  77  93  85
1    0  26  49  30  86  96  98
3   50  24  39  97  40
3    0  39  53  79
3    0  27  71  82
\end{verbatim}
For every ordered pair of different entries $(i,x),(k,y)$ in each
expanded row, with $x,y\in A$, record $(i,k,x-y)$. Direct enumeration
gives each triple with $0\le i,k<4$ and $x-y\ne0$ exactly once.
There are $6\cdot42+3\cdot20+6\cdot12=384=16\cdot24$ such entries.
This check is implemented in \texttt{rebuild} in \texttt{rebuild.py}.

Translate every expanded row by all $t\in A$ simultaneously in all
layers. Two points with different coordinates in $A$ occur together
exactly once, since the triple determines the two starter entries
and either point determines the translation. Each of the six expanded
fours meets each layer once, so its translates partition the 100 points.
Attach to these six partitions the points $100,\ldots,105$ in order,
one point in every block of its partition. For each $x\in A$ take
the four points with coordinate $x$ together with 106. These blocks
supply all equal-coordinate pairs across layers. The block of seven
extra points completes the design. The first displayed seven is still
a block, as we used the zero translation.

\subsection{From 107 to 639}
Take $G=\Z_{19}\times\Z_7\times\F_2^2$ of order 532 and
$H=\{0\}\times\Z_7\times\F_2^2$. Encode $(a,b,r)$ by $28a+4b+r$,
where $r$ is a two-bit integer and addition of these integers is
bitwise exclusive or. Set
\[
T(a,b,r)=(7a,2b,Rr),\qquad R=(0)(1\ 2\ 3).
\]
This is an automorphism of order three since the two multipliers have
order three and a permutation of the three nonzero vectors in
$\F_2^2$ preserves sums. Use the following starters.
\begin{verbatim}
1    0 132 264 192 288 380 424
1    0  56 392  84 292 388 440
1    0  37 214 315
3    0 220 152 301 225
3    0 348 516 473 294
3    0  65 126 427
3    0 185 250 211
3    0 357  82 195
3    0 237 114 455
3    0 209 346 291
3    0 105 178 495
3    0 481 242 379
3    0  29 362 115
\end{verbatim}
The two sevens, six fives and 25 fours after expansion give
$2\cdot42+6\cdot20+25\cdot12=504$ ordered differences.
Computing $x-y$ for distinct positions in each expanded row and
sorting the labels gives precisely $28,\ldots,531$ (function
\texttt{largest}). Thus all translates in $G$ cover the pairs lying
in different cosets of $H$ once each and no others.

Each expanded four contains each value of $r$ once. Number these rows
$j=0,\ldots,24$ in order. To the translate of row $j$ by $(a,b,s)$ attach the
point $532+4j+s$. For fixed $j,s$, a given point of $G$ determines
the unique row entry with the required last coordinate, and hence
$a,b$. Thus each of the first 100 extra points meets every point of
$G$ exactly once.

Place the 107-point design on $532,\ldots,638$, taking its first
displayed seven in order to $E=(632,\ldots,638)$ and the other points
in increasing order to $532,\ldots,631$. For each $a\in\Z_{19}$ make
five ordered groups of seven, $D_0=E$ and
\[
 D_{r+1}[b]=28a+4b+r,\qquad 0\le r<4,\quad 0\le b<7.
\]
Add $D_1,\ldots,D_4$ as blocks. For $x,t\in\Z_7$ also add the fives
$\{D_i[x+it]:0\le i<5\}$, using indices modulo seven. Any two
positions from different groups determine $x,t$ uniquely since the
difference of their group indices is invertible. This fills each
coset together with $E$, using the block $E$ already present just
once. In particular each point of $E$ meets every point of $G$.
The resulting counts are
\[
 b_5=31\cdot532+250+19\cdot49=17673,\qquad
 b_7=2\cdot532+151+19\cdot4=1291.
\]

\section{Other constructions}
The following guide to the reconstruction program groups the remaining
26 orders by the way pairs are covered.

\paragraph{Layers.}
At $77,95,115,153,157,173,177,179,235,237,279,299$ we use
simultaneous translations as at 107. The functions
\texttt{layers}, \texttt{rebuild}, \texttt{rotating} and
\texttt{rotate\_more} specify the layers and check the ordered
differences. At 235 the differences omitted are the multiples of 39
in $\Z_{117}$, so each of 39 groups has three points in each of two
layers. Adding a common point gives the 39 sevens that fill them.
At $153,177,237,279$ the automorphism cycles layers $1,2,3$ while
fixing layer 0 and multiplying coordinates by $w$. For these four
orders the parameters are
\[
\begin{array}{c|rrrr}
 v&153&177&237&279\\ \hline
 \text{layer size }n&37&43&49&61\\
 w&10&6&18&13\\
 \text{extra points }v-4n&5&5&41&35
\end{array}
\]
Each expanded four takes a separate extra point for its translates.
One further point completes all the vertical fours. We fill the extra
points by a single five, a cyclic design of order 41 or five groups of
seven with the same transversal construction as above.

\paragraph{Translations on a single group.}
At $291,363,471,475,507,559$ the expanded rows cover every nonzero
ordered difference once. At $253,359,419,443,459,479$ some differences
are reserved for separate fillings. For example, at 253 we omit the
union of the two coordinate subgroups of orders four and seven in
$\F_2^2\times\Z_9\times\Z_7$. Their intersection consists of zero.
Use the cosets of the latter subgroup as sevens and extend every
coset of the former by the same new point. At $359,419,459,479$
some rows have size $k=4$ or 6 before attachment. For each such row
$B$ the program chooses a map $f$ on translations with $k$ values.
The translate by $t$ receives extra point $f(t)$ from a separate set
of $k$ points. For each group element $z$ the values $f(z-x)$,
$x\in B$, run through that set once. This is precisely what is
needed for all pairs from $z$ to the attached points. At 359 the
fillings share a five, counted only once. The functions \texttt{first},
\texttt{second} and \texttt{cyclic} give the details.

\paragraph{Products and consequences.}
At 447 take five copies of the 95-point design sharing a single
seven. Keep that block once. Cover pairs between the five disjoint
sets of 88 remaining points with a transversal design. To see this
directly, label each set by $\F_8\times\F_{11}$. Use the fives
$(i,x+c_i t)$ for $0\le i<5$, one block for each choice of $x,t$
in the product ring, with the $c_i$ distinct in each coordinate.
Differences $c_i-c_j$ for $i\ne j$ are units. This is
\texttt{shared\_seven} in the program.

Existence at 303 and 559 already follows from \cite[Lemma 8.5]{ab}
with $n=38,70$. Both are even, at least six and outside $\{6,54,68\}$.
Fill the distinguished block of size $2n-1$ in the design of order
$8n-1$ with the design at 75 or 139 from \cite{old}. We supply a
construction using parallel classes at 303 (\texttt{resolvable})
and a separate cyclic example at 559.

\section*{How the work was made}
GPT constructed fifteen designs, Gemini twelve and Claude two. GPT checked the designs by Gemini and Claude. Gemini independently reconstructed all 29 designs, checked every pair and verified the deduction of the bound. GPT assembled the certificates and wrote the paper. These checks were made by AI models. Christopher Nelson set up the system and authorised it to deposit papers that pass its checks. Christopher Nelson has not checked the mathematics.

\end{document}